\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,hyperref,tikz,booktabs}
\usetikzlibrary{arrows.meta}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}\newtheorem{example}[theorem]{Example}
\tikzset{pipe/.style={line width=1.1pt, black}, markc/.style={circle, draw=red!70!black, line width=0.9pt,
  inner sep=2.6pt}, markpath/.style={red!70!black, line width=0.8pt, -{Stealth[length=4pt]}}}
\newcommand{\T}{\mathsf T}
\newcommand{\BPD}{\mathrm{BPD}^{\mathrm{fpf}}}
\newcommand{\FD}{\mathrm{FD}}
\newcommand{\lf}{\ell_{\mathrm{fpf}}}
\newcommand{\one}{\Theta}
\newcommand{\pop}{\mathrm{pop}}
\newcommand{\tl}[1]{\texttt{#1}}
\newcommand{\tb}{\tl{.}}
\newcommand{\tv}{\tl{|}}
\newcommand{\thz}{\tl{-}}
\newcommand{\tc}{\tl{+}}
\newcommand{\tr}{\tl{r}}
\newcommand{\tj}{\tl{j}}

\title[Pang's map for symmetric bumpless pipe dreams]{Pang's map is a bijection from reduced symmetric bumpless pipe
dreams to fpf-involution pipe dreams}
\author{Vamshi Jandhyala}
\date{4 December 2026}

\begin{document}
\begin{abstract}
For a fixed-point-free involution $z$, Hamaker, Marberg and Pawlowski expand the fpf-involution Schubert polynomial
of $z$ over fpf-involution pipe dreams, and Hamaker and Weigandt expand it over reduced symplectic bumpless pipe
dreams, which correspond to the reduced bumpless pipe dreams fixed by transposition. In his 2022 MPhil thesis Pang
proposed a map $\psi$ from the second family to the first, a symmetric version of the canonical bijection of Gao and
Huang, and conjectured that it is a bijection. Hamaker and Weigandt recorded this as the reduced case of their
Problem~7.2. We prove the conjecture. Each step of Pang's map is a sequence of symmetric shifts, each a pair of
mirrored Gao--Huang column moves; we show that the two moves of a shift always stop in the same row, so every shift
preserves symmetry and the step lowers the fpf-length by one (only its final shift changes the involution), and
that a step can be undone once its output and its pop are known. The heart of the proof is an order condition on consecutive
steps that start in the same row: the second step pops a smaller column. We prove it with an invariant of the
second step that refers only to the vertical runs left behind by the first. Everything except two cited results
(a reading-word characterisation of fpf-involution pipe dreams and the equality of the two counts) is formalised in
Lean~4 with Mathlib.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Schubert polynomials have two families of combinatorial models: reduced pipe dreams, and the bumpless pipe dreams
of Lam, Lee and Shimozono \cite{LLS2021}. Gao and Huang
\cite{GH2023} found a canonical bijection between the two families for each permutation $w$. It repeats an operation
$\nabla$ that removes one crossing from a bumpless pipe dream and records where it did so, and the recorded positions
form a pipe dream.

For a fixed-point-free involution $z\in S_n$ ($n$ even) there are again two models. Hamaker, Marberg and Pawlowski
\cite[Thm.~1.5]{HMP2022} write the fpf-involution Schubert polynomial as
\begin{equation}\label{eq:hmp}
\hat{\mathfrak S}^{\mathrm{FPF}}_z=\sum_{D\in\FD(z)}\ \prod_{(i,j)\in D}(x_i+x_j),
\end{equation}
a sum over the fpf-involution pipe dreams $\FD(z)$, which are subsets of the strict lower triangle of $[n]\times[n]$.
Hamaker and Weigandt \cite[Cor.~5.22]{HW2026} write the same polynomial as a sum over reduced symplectic bumpless pipe
dreams, and these correspond to the reduced bumpless pipe dreams of $z$ that are fixed by transposition
\cite[Prop.~5.4]{HW2026}. We write $\BPD(z)$ for this set.

Pang \cite[Def.~5.2.2]{Pang2022} defined a symmetric version $\nabla^{\mathrm{fpf}}$ of the Gao--Huang step, which
removes a mirrored pair of crossings and records a pop $(a,r)$, and the map
\[
\psi(B)=\{(a_1-r_1+1,\,r_1),\ \dots,\ (a_\ell-r_\ell+1,\,r_\ell)\},
\]
where $(a_i,r_i)=\pop\bigl((\nabla^{\mathrm{fpf}})^{i-1}B\bigr)$ and $\ell=\lf(z)$ is the number of steps.

\begin{example}\label{ex:intro}
Take $n=6$ and $z=361542$, the involution $(1\,3)(2\,6)(4\,5)$. It has length $9$ and fpf-length
$\lf(z)=(9-3)/2=3$. Figure~\ref{fig:example} shows its three reduced symmetric bumpless pipe dreams. Each takes three
steps to reach the minimal involution $\one=214365$, and the pops and images are
\[
\begin{array}{lll}
B_1: & (5,1),(4,1),(2,1) & \psi(B_1)=\{(2,1),(4,1),(5,1)\},\\
B_2: & (5,1),(2,1),(4,2) & \psi(B_2)=\{(2,1),(3,2),(5,1)\},\\
B_3: & (2,1),(5,2),(4,2) & \psi(B_3)=\{(2,1),(3,2),(4,2)\}.
\end{array}
\]
These are exactly the three elements of $\FD(z)$. In $B_1$ all three steps start in the same row ($r=1$) and the pops
decrease, $5>4>2$. Theorem~\ref{thm:O2} says that this always happens; it is the order condition behind both halves of the
proof below.
\end{example}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\input{fig_example.tex}
\end{tikzpicture}
\caption{The three reduced symmetric bumpless pipe dreams of $z=361542$ (diagonal dashed), with their pops and the
cells of $\psi(B)$ in the strict lower triangle (filled squares; rows $2,\dots,6$ from top to bottom, columns
$1,\dots,5$).}\label{fig:example}
\end{figure}

\begin{conjecture}[Pang {\cite[Conj.~5.2.3]{Pang2022}}]\label{conj:pang}
For every fixed-point-free involution $z$, $\psi$ is a bijection $\BPD(z)\to\FD(z)$.
\end{conjecture}

Pang checked the conjecture by computer. Hamaker and Weigandt \cite[Problem~7.2]{HW2026} ask for a natural bijection
between symplectic Hecke pipe dreams and marked symplectic bumpless pipe dreams, and point to Pang's conjecture as a
proposed solution of the reduced case.

\begin{theorem}\label{thm:main}
Conjecture~\ref{conj:pang} holds: for every even $n$ and every fixed-point-free involution $z\in S_n$, Pang's map
$\psi$ is a bijection from $\BPD(z)$ onto $\FD(z)$.
\end{theorem}

\subsection*{The proof in outline}
Four statements give Theorem~\ref{thm:main}.
\begin{enumerate}
\item[(P1)] A step is well defined, maps $\BPD(z)$ to $\BPD(s_azs_a)$ where $a$ is its pop column, and lowers $\lf$ by
one (Theorem~\ref{thm:sync}).
\item[(P2)] $\psi(B)$ lies in the strict lower triangle and has a reading word that is an fpf-involution word for $z$,
so $\psi(B)\in\FD(z)$ by a theorem of Hamaker, Marberg and Pawlowski (Theorem~\ref{thm:P2}).
\item[(P3)] A step can be undone once its output and its pop are known, so $\psi$ is injective
(Theorem~\ref{thm:P3}, Corollary~\ref{cor:inj}).
\item[(P4)] $|\BPD(z)|=|\FD(z)|$, from the two expansions of $\hat{\mathfrak S}^{\mathrm{FPF}}_z$ at $x=1$
(Proposition~\ref{prop:count}).
\end{enumerate}
A step is a sequence of symmetric shifts, and a symmetric shift is a pair of Gao--Huang column moves, the second
applied to the transpose of the result of the first. The
point of (P1) is that the second move is the mirror image of the first, even when the moved rectangle meets the
diagonal. This is the common case, not a corner case: at $n=8$, $1{,}847$ of the $3{,}237$ symmetric shifts have a
rectangle that meets its mirror.

Both (P2) and (P3) need an order condition on the pops: the row $r$ never decreases from one step to the next, and
when it stays the same the pop column strictly decreases (Theorem~\ref{thm:O2}). The second half is the main new
ingredient. A step leaves behind vertical \emph{runs}, one for each column move, and we show that throughout the next
step its mark stays strictly left of one of these runs. The invariant that carries this through slides, column moves
and diagonal hops (Proposition~\ref{prop:inv}) refers only to the current state and the runs.

\subsection*{Formalisation}
Theorems~\ref{thm:sync}, \ref{thm:O2}, \ref{thm:P2} (up to the cited reading-word theorem) and \ref{thm:P3} are
formalised in Lean~4 with Mathlib. The formal statement is that $\psi$ is defined on every reduced symmetric bumpless
pipe dream of a fixed-point-free involution, is injective, and has an image in the strict lower triangle whose
column reading word is an fpf-involution word for $z$. The two cited results, \cite[Thm.~3.12]{HMP2022} and the
count (P4), are not formalised. Section~\ref{sec:lean} lists the files and theorem names.

\subsection*{Conventions}
Throughout, $n$ is even, rows are numbered $1,\dots,n$ from top to bottom and columns from left to right, and a cell
is written $(\text{row},\text{column})$. We write $s_a$ for the transposition $(a\ a{+}1)$, $\ell$ for Coxeter length,
$\one=2143\cdots n\,(n{-}1)$, and $\lf(z)=(\ell(z)-n/2)/2$ for a fixed-point-free involution $z$. The cell $(i,j)$ is
\emph{upper} if $i<j$ and \emph{lower} if $i>j$.

\section{Bumpless pipe dreams and the column move}\label{sec:bpd}

A \emph{bumpless pipe dream} on $[n]\times[n]$ fills each cell with one of six tiles: blank \tb, vertical \tv,
horizontal \thz, cross \tc, the elbow \tr\ joining the bottom and right edges, and the elbow \tj\ joining the left and
top edges. The tiles must match along edges, and $n$ pipes result: pipe $c$ enters through the bottom edge of column
$c$, travels up and right, and leaves through the right edge of some row $\pi(c)$. We say the bumpless pipe dream is
\emph{of} $\pi$, and it is \emph{reduced} if no two pipes cross twice. (Conventions differ by $\pi\leftrightarrow
\pi^{-1}$; for involutions this makes no difference.)

The \emph{transpose} $B^\T$ reflects $B$ in the main diagonal and exchanges \tv\ with \thz; the other four tiles are
fixed. It sends pipe $c$ of $B$ to pipe $\pi(c)$ of $B^\T$, and maps bumpless pipe dreams of $\pi$ to those of
$\pi^{-1}$. We call $B$ \emph{symmetric} if $B^\T=B$, and write $\BPD(z)$ for the reduced symmetric bumpless pipe
dreams of a fixed-point-free involution $z$.

\begin{lemma}[crossing count]\label{lem:count}
In a bumpless pipe dream of $\pi$, pipes $c<d$ cross an odd number of times if and only if $\pi(c)>\pi(d)$. Hence the
number of crosses is at least $\ell(\pi)$, with equality if and only if the bumpless pipe dream is reduced.
\end{lemma}

\begin{proof}
Sweep a frontier through the grid. The order of the pipes along the frontier changes only at crosses, where two
adjacent pipes swap; elbows, straight tiles and blanks keep it. At the start the order is by entry column and at the
end by exit row. The second statement follows by summing over pairs.
\end{proof}

The \emph{column move} of Gao and Huang \cite[Def.~3.1]{GH2023} acts at a blank $(x,y)$ whose right neighbour
$(x,y+1)$ is not blank. Let $p$ be the pipe through $(x,y+1)$; it enters that cell from below, since its left
neighbour is blank. Walk down column $y+1$ from row $x$. In a reduced bumpless pipe dream one of two things happens.
\begin{enumerate}
\item[(i)] The walk meets a \tj\ at some row $x_1>x$, where $p$ entered column $y+1$ from the left. Then $p\ne y+1$.
\item[(ii)] The walk meets no \tj. Then $p=y+1$ runs up column $y+1$ from the bottom, pipe $y$ leaves column $y$ at
its \tr\ in some row $x_1>x$, and the two pipes cross at $(x_1,y+1)$.
\end{enumerate}
The move reroutes $p$ (in case (ii), the lower part of pipe $y$) to run up column $y$ from row $x_1$ to row $x$ and
then right; each pipe that had a vertical segment in column $y$ between rows $x$ and $x_1$ is drooped into column
$y+1$. Figure~\ref{fig:step} shows two moves.

\begin{lemma}[one column move]\label{lem:A}
Let $D$ be a reduced bumpless pipe dream of $\pi$ and $(x,y)$ a blank with $(x,y+1)$ not blank, $y<n$. The column move
at $(x,y)$ is defined and gives a reduced bumpless pipe dream $D'$ that differs from $D$ only in the rectangle
$[x,x_1]\times\{y,y+1\}$. In case~(i), $D'$ is a bumpless pipe dream of $\pi$, $(x,y)$ becomes \tr\ and
$(x_1,y+1)$ becomes blank. In case~(ii), $D'$ is a bumpless pipe dream of $\pi s_y$ with $\ell(\pi s_y)=\ell(\pi)-1$.
The stop row $x_1$ and the new tiles depend only on columns $y$ and $y+1$ of $D$.
\end{lemma}

\begin{proof}
Every pipe $v$ with a vertical piece in column $y$ strictly between rows $x$ and $x_1$ turns right at an elbow
$(w,y)$ with $x<w$, because it cannot reach the blank $(x,y)$, and then crosses $p$ at $(w,y+1)$. Going down, $v$
entered column $y$ at a \tj\ in some row $z'$ or from the bottom. If $z'\ge x_1$ or $v$ came from the bottom, then
$v$ passes row $x_1$ in column $y$ and crosses $p$ a second time there (case~(i) with $p$ horizontal at $(x_1,y)$),
or meets a one-pipe tile, which is impossible. So each such $v$ occupies an interval $[w,z']$ of column $y$ with
$x<w<z'<x_1$, and these intervals are disjoint. The move sends each $v$ right along row $z'$ to column $y+1$, up to row
$w$, and right, and sends the moved pipe up column $y$ from row $x_1$ to row $x$ and then right into $(x,y+1)$. A
tile-by-tile check (written out in the Lean file \texttt{ColMove}) shows that the result is a bumpless pipe dream: column $y$ gets \tr\ at row $x$, a vertical
through the old horizontals (\tv\ or \tc), a \tc\ at each $z'$, and at row $x_1$ a \tj\ or a \tv; column $y+1$ gets
the drooped segments (\tj\ at $z'$, \tr\ at $w$), the old horizontals, and at row $x$ the old tile with its lower
input now from the left (\tv\ becomes \tj, \tr\ becomes \thz). In case~(i) $(x_1,y+1)$ becomes blank and in case~(ii)
an \tr. Each cross of $p$ with a drooped pipe moves from $(w,y+1)$ to $(z',y)$, and in case~(ii) the cross of
pipes $y$ and $y+1$ at $(x_1,y+1)$ disappears. So the number of crosses is unchanged in case~(i), with the same
permutation, and drops by one in case~(ii), where pipes $y,y+1$ have been uncrossed. Lemma~\ref{lem:count} shows that
$D'$ is reduced.
\end{proof}

\section{Symmetric bumpless pipe dreams and Pang's step}\label{sec:step}

\begin{lemma}[diagonal tiles]\label{lem:B}
In a symmetric bumpless pipe dream of a fixed-point-free involution $z$, every diagonal tile is blank or a cross of
two pipes $c$ and $z(c)$.
\end{lemma}

\begin{proof}
Transposition fixes the tile $(i,i)$, sends pipe $c$ to pipe $z(c)$ and exchanges \tv\ and \thz, so neither of these
lies on the diagonal. An elbow there carries a single pipe $c$ with $z(c)=c$, which is excluded. A cross carries a
pair $\{c,d\}$ with $\{z(c),z(d)\}=\{c,d\}$, so $d=z(c)$.
\end{proof}

\begin{definition}[Pang {\cite[Defs.~5.2.1, 5.2.2]{Pang2022}}]\label{def:step}
Let $B\in\BPD(z)$ with $z\ne\one$. For a blank $(x,y)$ off the diagonal with $(x,y+1)$ not blank, the
\emph{symmetric shift} at $(x,y)$ applies the column move at $(x,y)$ to $B$, transposes, applies the column move at
$(x,y)$ again, and transposes back. The \emph{step} $\nabla^{\mathrm{fpf}}$ runs as follows.
\begin{enumerate}
\item Let $x_0$ be the first row of $B$ with a blank off the diagonal, $(x_0,y)$ the rightmost such blank, and
$r=1+\lfloor(x_0-1)/2\rfloor$. The \emph{mark} is $(x,y)=(x_0,y)$.
\item While $(x,y+1)$ is blank: if $x\ne y+1$, \emph{slide} the mark to $(x,y+1)$; if $x=y+1$, so that $(x,y+1)$ is
diagonal, \emph{hop} to $(x-1,y+1)=(y,y+1)$.
\item Apply the symmetric shift at the mark. If the moved pipe $p$ is $y+1$ (the shift is \emph{final}), stop, and
set $\nabla^{\mathrm{fpf}}B$ to the result and $\pop(B)=(y,r)$. Otherwise move the mark to $(x_1,y+1)$, where $x_1$ is
the stop row, and return to (2).
\end{enumerate}
\end{definition}

A step is a walk of the mark through \emph{states} $(C,X,Y)$, where $C$ is the current grid and the mark $(X,Y)$ is a
blank of $C$. Figure~\ref{fig:step} shows the first step on $B_1$ of Example~\ref{ex:intro}: a shift at $(1,4)$ that
stops in row $2$, then a final shift at $(2,5)$ with stop row $4$; the pop is $(5,1)$.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\draw[black!25, dashed] (0.000,3.000) -- (0.500,2.500);
\draw[black!25, dashed] (0.500,2.500) -- (1.000,2.000);
\draw[black!25, dashed] (1.000,2.000) -- (1.500,1.500);
\draw[black!25, dashed] (1.500,1.500) -- (2.000,1.000);
\draw[black!25, dashed] (2.000,1.000) -- (2.500,0.500);
\draw[black!25, dashed] (2.500,0.500) -- (3.000,0.000);
\draw[black!30] (0.000,0.000) grid[step=0.5] (3.000,3.000);
\draw[pipe] (2.250,2.500) to[out=90,in=180] (2.500,2.750);
\draw[pipe] (2.500,2.750) -- (3.000,2.750);
\draw[pipe] (1.250,2.000) to[out=90,in=180] (1.500,2.250);
\draw[pipe] (1.500,2.250) -- (2.000,2.250);
\draw[pipe] (2.000,2.250) to[out=0,in=-90] (2.250,2.500);
\draw[pipe] (2.750,2.000) to[out=90,in=180] (3.000,2.250);
\draw[pipe] (0.750,1.500) to[out=90,in=180] (1.000,1.750);
\draw[pipe] (1.250,1.500) -- (1.250,2.000);
\draw[pipe] (1.000,1.750) -- (1.500,1.750);
\draw[pipe] (1.500,1.750) -- (2.000,1.750);
\draw[pipe] (2.000,1.750) -- (2.500,1.750);
\draw[pipe] (2.750,1.500) -- (2.750,2.000);
\draw[pipe] (2.500,1.750) -- (3.000,1.750);
\draw[pipe] (0.750,1.000) -- (0.750,1.500);
\draw[pipe] (1.250,1.000) -- (1.250,1.500);
\draw[pipe] (2.250,1.000) to[out=90,in=180] (2.500,1.250);
\draw[pipe] (2.750,1.000) -- (2.750,1.500);
\draw[pipe] (2.500,1.250) -- (3.000,1.250);
\draw[pipe] (0.250,0.500) to[out=90,in=180] (0.500,0.750);
\draw[pipe] (0.500,0.750) to[out=0,in=-90] (0.750,1.000);
\draw[pipe] (1.250,0.500) -- (1.250,1.000);
\draw[pipe] (1.750,0.500) to[out=90,in=180] (2.000,0.750);
\draw[pipe] (2.250,0.500) -- (2.250,1.000);
\draw[pipe] (2.000,0.750) -- (2.500,0.750);
\draw[pipe] (2.750,0.500) -- (2.750,1.000);
\draw[pipe] (2.500,0.750) -- (3.000,0.750);
\draw[pipe] (0.250,0.000) -- (0.250,0.500);
\draw[pipe] (0.750,0.000) to[out=90,in=180] (1.000,0.250);
\draw[pipe] (1.250,0.000) -- (1.250,0.500);
\draw[pipe] (1.000,0.250) -- (1.500,0.250);
\draw[pipe] (1.750,0.000) -- (1.750,0.500);
\draw[pipe] (1.500,0.250) -- (2.000,0.250);
\draw[pipe] (2.250,0.000) -- (2.250,0.500);
\draw[pipe] (2.000,0.250) -- (2.500,0.250);
\draw[pipe] (2.750,0.000) -- (2.750,0.500);
\draw[pipe] (2.500,0.250) -- (3.000,0.250);
\node[markc] at (1.750,2.750) {};
\node[markc] at (2.250,2.250) {};
\draw[markpath] (1.750,2.750) -- (2.250,2.250);
\node[font=\tiny] at (0.250,-0.220) {1};
\node[font=\tiny] at (0.750,-0.220) {2};
\node[font=\tiny] at (1.250,-0.220) {3};
\node[font=\tiny] at (1.750,-0.220) {4};
\node[font=\tiny] at (2.250,-0.220) {5};
\node[font=\tiny] at (2.750,-0.220) {6};
\node[font=\small] at (1.5,3.35) {$B_1$};
\draw[black!25, dashed] (4.600,3.000) -- (5.100,2.500);
\draw[black!25, dashed] (5.100,2.500) -- (5.600,2.000);
\draw[black!25, dashed] (5.600,2.000) -- (6.100,1.500);
\draw[black!25, dashed] (6.100,1.500) -- (6.600,1.000);
\draw[black!25, dashed] (6.600,1.000) -- (7.100,0.500);
\draw[black!25, dashed] (7.100,0.500) -- (7.600,0.000);
\draw[black!30] (4.600,0.000) grid[step=0.5] (7.600,3.000);
\draw[pipe] (6.350,2.500) to[out=90,in=180] (6.600,2.750);
\draw[pipe] (6.600,2.750) -- (7.100,2.750);
\draw[pipe] (7.100,2.750) -- (7.600,2.750);
\draw[pipe] (5.850,2.000) to[out=90,in=180] (6.100,2.250);
\draw[pipe] (6.100,2.250) to[out=0,in=-90] (6.350,2.500);
\draw[pipe] (6.850,2.000) to[out=90,in=180] (7.100,2.250);
\draw[pipe] (7.100,2.250) -- (7.600,2.250);
\draw[pipe] (5.350,1.500) to[out=90,in=180] (5.600,1.750);
\draw[pipe] (5.850,1.500) -- (5.850,2.000);
\draw[pipe] (5.600,1.750) -- (6.100,1.750);
\draw[pipe] (6.100,1.750) -- (6.600,1.750);
\draw[pipe] (6.850,1.500) -- (6.850,2.000);
\draw[pipe] (6.600,1.750) -- (7.100,1.750);
\draw[pipe] (7.100,1.750) -- (7.600,1.750);
\draw[pipe] (4.850,1.000) to[out=90,in=180] (5.100,1.250);
\draw[pipe] (5.100,1.250) to[out=0,in=-90] (5.350,1.500);
\draw[pipe] (5.850,1.000) -- (5.850,1.500);
\draw[pipe] (6.850,1.000) -- (6.850,1.500);
\draw[pipe] (7.350,1.000) to[out=90,in=180] (7.600,1.250);
\draw[pipe] (4.850,0.500) -- (4.850,1.000);
\draw[pipe] (5.350,0.500) to[out=90,in=180] (5.600,0.750);
\draw[pipe] (5.850,0.500) -- (5.850,1.000);
\draw[pipe] (5.600,0.750) -- (6.100,0.750);
\draw[pipe] (6.100,0.750) -- (6.600,0.750);
\draw[pipe] (6.850,0.500) -- (6.850,1.000);
\draw[pipe] (6.600,0.750) -- (7.100,0.750);
\draw[pipe] (7.350,0.500) -- (7.350,1.000);
\draw[pipe] (7.100,0.750) -- (7.600,0.750);
\draw[pipe] (4.850,0.000) -- (4.850,0.500);
\draw[pipe] (5.350,0.000) -- (5.350,0.500);
\draw[pipe] (5.850,0.000) -- (5.850,0.500);
\draw[pipe] (6.350,0.000) to[out=90,in=180] (6.600,0.250);
\draw[pipe] (6.850,0.000) -- (6.850,0.500);
\draw[pipe] (6.600,0.250) -- (7.100,0.250);
\draw[pipe] (7.350,0.000) -- (7.350,0.500);
\draw[pipe] (7.100,0.250) -- (7.600,0.250);
\node[font=\tiny] at (4.850,-0.220) {1};
\node[font=\tiny] at (5.350,-0.220) {2};
\node[font=\tiny] at (5.850,-0.220) {3};
\node[font=\tiny] at (6.350,-0.220) {4};
\node[font=\tiny] at (6.850,-0.220) {5};
\node[font=\tiny] at (7.350,-0.220) {6};
\node[font=\small] at (6.1,3.35) {$\nabla^{\mathrm{fpf}} B_1$};
\draw[-{Stealth}, thick] (3.3,1.5) -- (4.3,1.5);
\end{tikzpicture}
\caption{One step on $B_1$. The mark starts at $(1,4)$, the rightmost blank of row $1$ off the diagonal. The
symmetric shift there moves the pipe of $(1,5)$ into column $4$ and, by symmetry, into row $4$; the mark lands at
$(2,5)$ (arrow), where the final shift uncrosses pipes $5$ and $6$ and their mirror images.}\label{fig:step}
\end{figure}

\begin{lemma}[where the mark can be]\label{lem:C}
At every state of a step the mark $(X,Y)$ satisfies $X\ne Y$, and no symmetric shift is applied at a mark with
$X=Y+1$.
\end{lemma}

\begin{proof}
The first mark is upper: a lower blank off the diagonal in row $x_0$ would mirror to a blank off the diagonal in an
earlier row. If a slide meets $X=Y+1$ with $(X,Y+1)$ blank, the rule hops. If $(Y+1,Y+1)$ is not blank, it is a
cross by Lemma~\ref{lem:B}, but a cross needs a pipe entering from the left, and its left neighbour is the blank
mark. So no shift happens at $X=Y+1$. Finally, after a non-final shift the mark lands on the old \tj\ of $p$ at
$(x_1,y+1)$, which is not diagonal by Lemma~\ref{lem:B}.
\end{proof}

\begin{lemma}[overlap shape]\label{lem:D}
Let a symmetric shift at $(x,y)$ have first move with stop row $x_1$, rectangle $R=[x,x_1]\times\{y,y+1\}$ and mirror
$R^\T=\{y,y+1\}\times[x,x_1]$. If $R$ meets $R^\T$, then $x\le y-1$, $x_1\ge y+2$, $R\cap R^\T$ is the block
$\Delta=\{y,y+1\}^2$, and the tiles of $\Delta$ in the order $(y,y),(y,y+1),(y+1,y),(y+1,y+1)$ are either
$\tc\,\tc\,\tc\,\tc$ (type A) or $\tb\,\tv\,\thz\,\tc$ (type B). In all cases $x_1\ne y$ and $x_1\ne y+1$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:C}, $x\le y-1$ or $x\ge y+2$, and in the second case $R$ and $R^\T$ are disjoint and $x_1>x\ge
y+2$. So let $x\le y-1$. If $x_1=y$: in case~(i) either $p$ passes $(y,y)$ horizontally, so $(y,y)$ is a cross with
$z(p)$ vertical, and $z(p)$, turning right somewhere in $(x,y)$, would cross $p$ twice; or $(y,y)$ is $p$'s own \tr,
which Lemma~\ref{lem:B} excludes. In case~(ii) $(y,y)$ is the \tr\ of pipe $y$, also excluded. If $x_1=y+1$: in
case~(i) $(y+1,y+1)$ is a \tj, excluded; in case~(ii) it is a cross of $y$ and $y+1$, so $z(y)=y+1$, and $(y+1,y)$ is
the \tr\ of pipe $y$, whose mirror $(y,y+1)$ is then an \tr\ of pipe $y+1$, but pipe $y+1$ passes $(y,y+1)$
vertically. So $x_1\ge y+2$, and column $y+1$ in rows $y,y+1$ lies on $p$'s vertical run. Hence $(y+1,y+1)$ is a
cross, $(y+1,y)$ is the transpose of $(y,y+1)\in\{\tv,\tc\}$, and $(y,y)$ is a cross if $(y,y+1)$ is a cross (its
horizontal comes from the left) and blank otherwise.
\end{proof}

\begin{theorem}[the step is well defined]\label{thm:sync}
Let $B\in\BPD(z)$ and let a symmetric shift at $(x,y)$ be applied during a step. Then the two column moves stop in
the same row $x_1$ and are both final or both non-final. The result $B'$ is a reduced symmetric bumpless pipe dream.
If the shift is non-final, $B'$ is a bumpless pipe dream of $z$ and $(x_1,y+1)$ is blank in $B'$. If it is final, $B'$
is a bumpless pipe dream of $s_yzs_y$, with $\ell(s_yzs_y)=\ell(z)-2$; so $z(y)\ne y+1$, $s_yzs_y$ is fixed-point-free
and $\lf$ drops by one. Every step terminates with a final shift, so $\nabla^{\mathrm{fpf}}$ maps $\BPD(z)$ to
$\BPD(s_azs_a)$, where $(a,r)=\pop(B)$.
\end{theorem}

\begin{proof}
Let $B_1$ be the result of the first move, a reduced bumpless pipe dream by Lemma~\ref{lem:A}, equal to $B$ off $R$.
Since $B^\T=B$, the transpose $B_1^\T$ equals $B$ off $R^\T$.

\emph{Disjoint case.} The columns of $R^\T$ are $[x,x_1]$ and its rows $y,y+1$ are outside $[x,x_1]$, so $R^\T$ misses
columns $y,y+1$. Hence $B_1^\T$ agrees with $B$ on columns $y$ and $y+1$, and by Lemma~\ref{lem:A} the second move
stops at the same $x_1$, has the same type and writes the same tiles on $R$. The result is $B$ with $R$ replaced by
$B_1|_R$ and $R^\T$ by its transpose, which is symmetric.

\emph{Overlap case.} By Lemma~\ref{lem:D}, $x<y<y+1<x_1$ and $R\cap R^\T=\Delta$. In type B column $y$ has no vertical
in rows $y,y+1$; in type A its vertical there belongs to a drooped pipe whose interval contains rows $y$ and $y+1$ in
its interior. So inside $\Delta$ the first move only shifts $p$ from column $y+1$ to column $y$: type A stays
$\tc\tc\tc\tc$ and type B becomes $\tv\,\tb\,\tc\,\thz$. In $B_1^\T$, the walk down column $y+1$ from row $x$ meets the
same tiles as in $B$, except that in type B the tiles \tv, \tc\ at rows $y,y+1$ become \tc, \tv. Both are pass-through
tiles of one vertical run, so the second walk stops at the same $x_1$ with the same tile; in case~(ii) the lowest
\tr\ of column $y$ is at $x_1\ge y+2$, outside $R^\T$. The drooped intervals are the same, so the second move acts on
$R\setminus\Delta$ exactly as the first and on $\Delta$ again moves only the vertical. The result is symmetric, and it
is reduced by Lemma~\ref{lem:A}.

For a non-final shift both moves keep the permutation and $(x_1,y+1)$ is blank after the first; it is not in $R^\T$
since $x_1\notin\{y,y+1\}$ (Lemma~\ref{lem:D}). For a final shift the first move gives $zs_y$ of length $\ell(z)-1$ and
the second gives $s_yzs_y$ of length $\ell(z)-2$, which rules out $z(y)=y+1$. Termination: every slide, hop and shift
raises the mark column, and a blank never sits in column $n$, since the last tile of each row carries the pipe that
leaves there.
\end{proof}

\section{The first row of a step}\label{sec:first}

\begin{lemma}\label{lem:S}
Let $B\in\BPD(z)$ and let $x_0$ be the first row with a blank off the diagonal. Then $x_0=2k+1$ is odd, rows and
columns $1,\dots,2k$ form the blocks of $\one$ (for $i\le k$: $(2i-1,2i-1)$ blank, $(2i-1,2i)=(2i,2i-1)=\tr$,
$(2i,2i)=\tc$, horizontals to the right and verticals below), $(x_0,x_0)$ is blank, every blank off the diagonal lies
in $[x_0,n]^2$, and the blanks of row $x_0$ in columns $\ge x_0$ form an interval starting at $x_0$.
\end{lemma}

\begin{proof}
A blank $(i,j)$ with $j<x_0$ mirrors to a blank off the diagonal in row $j<x_0$, which is impossible. Row~$1$ of any
bumpless pipe dream is $c-1$ blanks, an \tr\ at $(1,c)$ and horizontals, since no pipe leaves row~$1$ upwards. If row
$1$ has no blank off the diagonal, then $c\le2$, and $c\ne1$ by Lemma~\ref{lem:B}, so $c=2$; then $(2,1)$ is an \tr\
by symmetry, $(2,2)$ is a cross of partners, the pipe through $(2,1)$ is pipe~$1$ (column $1$ below row $2$ mirrors the
horizontals of row~$1$), row~$2$ is $\tr\,\tc$ followed by horizontals, and $z(1)=2$. No other pipe enters rows or
columns $1,2$, so deleting them leaves a reduced symmetric bumpless pipe dream of the involution induced on
$\{3,\dots,n\}$, and we induct. At the first row with a blank off the diagonal, the row-$1$ argument in the subgrid
shows that the row starts with blanks followed by an \tr, and the diagonal cell is blank by Lemma~\ref{lem:B}.
\end{proof}

\begin{lemma}\label{lem:O13}
During a step from row $x_0$, every mark lies in a row $\ge x_0$ and a column $\ge x_0+1$, and no mark after the first
shift lies in row $x_0$. The first shift happens at the start $(x_0,y_s)$. The step changes no cell in a row or
column $<x_0$, and in row $x_0$ only $(x_0,y_s)$, which becomes \tr, and $(x_0,y_s+1)$, which stays non-blank. In
particular the pop satisfies $a\ge x_0+1=2r$, and the first row of $\nabla^{\mathrm{fpf}}B$ with a blank off the
diagonal is $\ge x_0$; so $r$ never decreases along $\psi$.
\end{lemma}

\begin{proof}
The start is upper by Lemma~\ref{lem:C}, and $(x_0,y_s+1)$ is not blank, since $y_s$ is the rightmost blank off the
diagonal and $y_s+1\ne x_0$. So the first shift happens at once. Column moves go down, every move raises the column,
and a hop lands in row $y$ with $y\ge y_s\ge x_0+1$. A rectangle $R$ then lies in rows $\ge x_0$ and columns
$\ge x_0+1$, and its mirror in rows $\ge x_0+1$, and only the first rectangle meets row $x_0$, at the two cells named.
\end{proof}

\begin{lemma}\label{lem:blanks}
A reduced symmetric bumpless pipe dream of $z$ has only diagonal blanks if and only if $z=\one$.
\end{lemma}

\begin{proof}
Pipe $c$ is a monotone path from the bottom of column $c$ to the right end of row $\pi(c)$, so it meets
$(n-c)+(n-\pi(c))+1$ cells. Summing over $c$ gives $n^2$ incidences of pipes and cells; a cross carries two pipes and
a blank none, so the numbers of blanks and crosses are equal, both $\ell(z)$ by Lemma~\ref{lem:count}. Each pair
$\{c,z(c)\}$ crosses exactly once, on the diagonal (the mirror of the crossing is a crossing of the same pair), so
there are $n/2$ diagonal crosses and $n/2$ diagonal blanks. Hence only diagonal blanks remain exactly when
$\ell(z)=n/2$, that is $z=\one$.
\end{proof}

\section{Consecutive steps in the same row}\label{sec:O2}

\begin{theorem}\label{thm:O2}
Let $B\in\BPD(z)$ and let $B\to B'\to B''$ be two consecutive steps that start in the same row $x_0$, with pops
$(a,r)$ and $(a',r)$. Then $a'<a$.
\end{theorem}

The proof compares the second step with the trail left by the first. The first step applies shifts at marks
$(t_1,c_1),\dots,(t_m,c_m)$, the last of them final. The $k$-th shift moves a pipe into column $c_k$ between its top
row $t_k$ and its stop row; call the stop row $b_k$ for $k<m$, and put $b_m=n$. The \emph{run} $k$ is the set of cells
$(z,c_k)$ with $t_k\le z\le b_k$. In Figure~\ref{fig:step} the runs are $(1,4),(2,4)$ and $(2,5),\dots,(6,5)$.

\begin{lemma}[runs]\label{lem:runs}
The runs of a step from row $x_0$, with pop $a$, have the following properties.
\begin{enumerate}
\item[(R1)] $t_1=x_0$, and $x_0\le t_k$ for all $k$; $c_m=a$; $t_k<b_k$ and $b_k\notin\{c_k,c_k+1\}$ for $k<m$.
\item[(R2)] For $k<m$, $c_k<c_{k+1}$, and either $t_{k+1}=b_k$ with $b_k\le c_k$ or $c_{k+1}<b_k$ (no hop), or
$t_{k+1}=b_k-1$ with $c_k+2\le b_k\le c_{k+1}$ (one hop).
\item[(R3)] In the output $B'$ the top cell $(t_k,c_k)$ of each run is \tr, every cell of run $k$ is non-blank, the cells
strictly between $t_k$ and $b_k$ are \tv\ or \tc, and every cell of the final run below its top is \tv\ or \tc.
\item[(R4)] The cells of row $x_0$ of $B'$ right of column $c_1$ and off the diagonal are not blank.
\end{enumerate}
\end{lemma}

\begin{proof}
(R1) $t_1=x_0$ and $t_k\ge x_0$ are Lemma~\ref{lem:O13}, $b_k\notin\{c_k,c_k+1\}$ is Lemma~\ref{lem:D}, and $c_m=a$
by definition. (R2) After shift $k$ the mark lands at $(b_k,c_k+1)$ and slides right. A slide never steps onto the
diagonal; at $(b_k,b_k-1)$ with the diagonal blank it hops to $(b_k-1,b_k)$, after which it is upper and cannot hop
again. Without a hop it stays on the side of the diagonal where it landed, which gives the two alternatives.
(R3) Right after shift $k$ the run is the new vertical of the moved pipe: an \tr\ at the top, \tv\ or \tc\ strictly
inside, and at the bottom the moved pipe's \tj\ or \tv\ (Lemma~\ref{lem:A}); in the overlap case the mirror part
changes the run only inside $\Delta$, where the column-$c_k$ tiles become \tc, \tv\ or stay \tc, \tc\
(Theorem~\ref{thm:sync}). For the final run, the cells below the stop row are \tv\ or \tc\ in both columns, since
pipes $a$ and $a+1$ run straight up from the bottom. Later shifts never touch run $k$: their marks lie in columns
$>c_k$ and in rows $\ge t_{k+1}$, so their rectangles lie in columns $>c_k$, and their mirrors lie in rows
$\{c_j,c_j+1\}$ with $c_j>c_k$ and columns from $t_j\ge b_k-1$; a mirror meets run $k$ only if
$t_j\le c_k<c_j\le b_k$, which with $t_j\ge b_k-1$ forces $c_k=b_k-1$, excluded by (R1).
(R4) By Lemma~\ref{lem:S} and the start rule, the cells of row $x_0$ right of $y_s=c_1$ and off the diagonal are not
blank in $B$, and by Lemma~\ref{lem:O13} the step keeps them non-blank.
\end{proof}

From (R1) and (R2): $t$, $b$ and $c$ are non-decreasing in $k$, $c$ strictly; $b_i\le t_j+1$ for $i<j$; every
$c_k\le a$; and every row from $t_k$ to $n$ is covered by some run $j\ge k$ (that is, $t_j\le z\le b_j$).

\begin{proposition}[the invariant]\label{prop:inv}
Let the second step be at a state $(C,X,Y)$. Then:
\begin{enumerate}
\item[(U)] $C$ agrees with $B'$ on every cell $(z,w)$ with $z\ge X$ and $w>Y$, and on every cell $(z,Y)$ with $z>X$;
\item[(A)] some run $j$ has $t_j\le X\le b_j$ and $Y<c_j$;
\item[(C)] if a run $i$ has $t_i\le X<b_i$ and $c_i\le Y$, then $X<Y$.
\end{enumerate}
\end{proposition}

In words: the second step has not yet touched anything to the right of its mark or below it in its column; some run
of the first step passes through the mark's row strictly to its right; and if the mark is at or right of a run that
continues below its row, then the mark is above the diagonal. Figure~\ref{fig:inv} draws the three conditions.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.42]
\fill[black!10] (6,0) rectangle (12,8);
\fill[black!10] (5,0) rectangle (6,7);
\draw[black!40] (0,0) rectangle (12,12);
\draw[black!30, dashed] (0,12) -- (12,0);
\foreach \x/\a/\b in {2.5/11.5/9.5, 4.5/10/7, 8.5/8.6/3.5, 10.5/4.5/0}{\draw[line width=2.4pt, blue!60!black] (\x,\a) -- (\x,\b);}
\node[circle, draw=red!70!black, line width=0.9pt, inner sep=2.6pt] at (5.5,7.5) {};
\node[font=\scriptsize, anchor=west] at (12.2,7.5) {row $X$};
\node[font=\scriptsize] at (5.5,12.6) {$Y$};
\node[font=\scriptsize] at (9,1.5) {(U)};
\node[font=\scriptsize, blue!60!black, anchor=west] at (8.7,9.2) {run $j$ of (A)};
\node[font=\scriptsize, blue!60!black, anchor=east] at (4.3,8.5) {run $i$};
\end{tikzpicture}
\caption{The invariant of Proposition~\ref{prop:inv}, schematically. Thick segments: the runs of the first step.
Circle: the mark $(X,Y)$ of the second step, here above the diagonal (dashed). Shaded: the cells where the current grid still equals $B'$. A run
$i$ that passes the mark's row at or left of the mark (here it ends in row $X$, which is allowed) would force the mark
above the diagonal if it continued below row $X$.}\label{fig:inv}
\end{figure}

\begin{proof}
We check the start and then each kind of move. Write $\mathrm{nb}$ for ``not blank''.

\emph{Start.} The second step starts at $(B',x_0,y'_s)$, where $y'_s$ is the rightmost blank of row $x_0$ off the
diagonal. (U) holds because $C=B'$, and (C) holds because $x_0<y'_s$. For (A) take run~$1$: $t_1=x_0\le b_1$. Its top
$(x_0,c_1)$ is an \tr, so $y'_s\ne c_1$, and $y'_s>c_1$ is impossible by (R4). So $y'_s<c_1$.

\emph{Slide} from $(X,Y)$ to $(X,Y+1)$, where $(X,Y+1)$ is blank in $C$, hence in $B'$ by (U). Condition (U) only
loses cells. For (A), if $c_j=Y+1$ then $(X,c_j)$ is a cell of run $j$, nb in $B'$ by (R3), a contradiction; so
$c_j>Y+1$. For (C), a run $i$ with $c_i\le Y$ is handled by (C) before the slide, and $c_i=Y+1$ is excluded in the
same way.

\emph{Hop} from $(y+1,y)$ to $(y,y+1)$, where $(y+1,y+1)$ is blank in $C$ and so in $B'$. (C) holds since
$y<y+1$. For (U), the new cells in rows $\ge y+1$ were covered before; a new cell $(y,w)$ with $w\ge y+2$ is the
mirror of $(w,y)$, which lies below the old mark in its column, and both $C$ and $B'$ are symmetric. For (A), take the
run $j$ of (A) before the hop. Its cell $(y+1,c_j)$ is nb, so $c_j\ne y+1$, and $c_j\ge y+2$. If $t_j\le y$, run $j$
covers row $y$. Otherwise $t_j=y+1$, and $j\ge2$ because $t_1=x_0\le y-1$ (Lemma~\ref{lem:O13}). Let $k=j-1$ and
apply (R2). Without a hop, $b_k=y+1<c_j$, so $b_k\le c_k$, and $b_k\ne c_k$ by (R1); so $c_k\ge y+2$, and run $k$
covers row $y$ since $t_k<b_k$. With a hop, $b_k=y+2$ and $c_k\le y$; then run $k$ satisfies $t_k\le y+1<b_k$ and
$c_k\le y$, and (C) before the hop gives $y+1<y$, a contradiction.

\emph{Non-final shift} at $(X,Y)$ with stop row $x_1>X$. The new mark is $(x_1,Y+1)$, which held a \tj\ of $C$, and by
(U) also of $B'$. The shift changes only $R$ and $R^\T$ (Theorem~\ref{thm:sync}); neither meets the new region of (U),
because cells of $R$ are in columns $Y,Y+1$ and rows $\le x_1$, and a cell of $R^\T$ in that region would need
$x_1\le Y+1<x_1$. For (A), if $c_j>Y+1$, a run at or after $j$ covers row $x_1$ with column $\ge c_j$. If $c_j=Y+1$,
then $(x_1,c_j)$ is a \tj\ of $B'$, so by (R3) $x_1$ is neither the top nor an inner row of run $j$, and run $j$ is not
the final run; as $x_1>X\ge t_j$, we get $x_1\ge b_j$, and a run at or after $j+1$ covers row $x_1$ with column
$\ge c_{j+1}>Y+1$. For (C), let run $i$ have $t_i\le x_1<b_i$ and $c_i\le Y+1$. If $c_i=Y+1$, the \tj\ at $(x_1,Y+1)$
would be the top or an inner cell of run $i$, contrary to (R3). If $c_i\le Y<c_j$, then $i<j$, so $b_i\le t_j+1\le
X+1\le x_1<b_i$, a contradiction. So (C) holds vacuously.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:O2}]
The second step ends with a final shift at some state $(C,X,Y)$ and pops $a'=Y$. By (A) some run has column
$c_j>Y$, and $c_j\le c_m=a$.
\end{proof}

\begin{remark}
The invariant was found by testing candidate conditions on every state of every second step for $n\le10$;
(U), (A) and (C) hold at all of them. An earlier proof used a barrier formed by the
largest run column in each row and needed the history of the second step to handle hops; condition (C) replaces
that history.
\end{remark}

\section{Reading words and \texorpdfstring{$\FD(z)$}{FD(z)}}\label{sec:P2}

A \emph{reading order} on $[n]\times[n]$ is a linear extension $\omega$ of the partial order $\le_{NE}$, where
$(i,j)\le_{NE}(i',j')$ if $i\le i'$ and $j\ge j'$. The reading word of $D\subseteq[n]\times[n]$ lists the letters
$i+j-1$ of its cells $(i,j)$ in increasing $\omega$-order. An \emph{fpf-involution word} for $z$ is a word
$b_1\cdots b_l$ of minimal length with $z=s_{b_l}\cdots s_{b_1}\one s_{b_1}\cdots s_{b_l}$ \cite[Sec.~2]{HMP2022}.

\begin{theorem}[Hamaker, Marberg and Pawlowski {\cite[Def.~3.4, Thm.~3.12]{HMP2022}}]\label{thm:HMP}
A subset $D$ of the strict lower triangle $\{(i,j):i>j\}$ lies in $\FD(z)$ if and only if some reading word of $D$ is
an fpf-involution word for $z$.
\end{theorem}

\begin{theorem}\label{thm:P2}
Let $B\in\BPD(z)$ with pops $(a_1,r_1),\dots,(a_\ell,r_\ell)$. Then $\psi(B)$ has $\ell$ cells, all in the strict lower
triangle, and its reading word for the column order (columns from right to left, each from top to bottom) is
$a_\ell a_{\ell-1}\cdots a_1$, an fpf-involution word for $z$. Hence $\psi(B)\in\FD(z)$.
\end{theorem}

\begin{proof}
The cell of step $i$ is $(a_i-r_i+1,r_i)$, and $a_i-r_i+1>r_i$ because $a_i\ge2r_i$ (Lemma~\ref{lem:O13}). Its letter
is $(a_i-r_i+1)+r_i-1=a_i$. By Lemma~\ref{lem:O13} the $r_i$ are non-decreasing, and by Theorem~\ref{thm:O2} the $a_i$
strictly decrease while $r_i$ is constant. So the cells are distinct, and listing them for $i=\ell,\dots,1$ goes
through the columns $r$ from right to left and, within a column, through increasing $a$, that is, from top to bottom.
This is the column order, which is a reading order. By Theorem~\ref{thm:sync}, $z=s_{a_1}\cdots s_{a_\ell}\,z_\ell\,
s_{a_\ell}\cdots s_{a_1}$ where $z_\ell$ is the involution after the last step; by Lemma~\ref{lem:blanks}, $z_\ell=\one$,
and $\ell=\lf(z)$ is the minimal length because each conjugation changes $\lf$ by at most one. So $a_\ell\cdots a_1$ is
an fpf-involution word for $z$, and Theorem~\ref{thm:HMP} finishes the proof.
\end{proof}

\section{Undoing a step}\label{sec:P3}

\begin{theorem}\label{thm:P3}
If $\nabla^{\mathrm{fpf}}B=\nabla^{\mathrm{fpf}}\tilde B$ and $\pop(B)=\pop(\tilde B)$, then $B=\tilde B$.
\end{theorem}

\begin{proof}
We reconstruct the step backwards from its output $B'$ and its pop $(a,r)$.

\emph{One column move.} After a non-final move at $(x,y)$ with stop row $x_1$, the cell $(x_1,y+1)$ is blank, and the
moved pipe runs up column $y$ from row $x_1$ to an \tr\ at row $x$ with only \tv\ and \tc\ between. So $x$ is the
first \tr\ above row $x_1$ in column $y$, and the rectangle $R$ can be rebuilt from the moved tiles. After a final
move with pop column $a$, pipe $a$ runs up column $a$ from the bottom to an \tr\ at row $x$, so $x$ is again
determined. The stop row $x_1$ of a final move is the lowest \tr\ in column $a+1$ of the output: the move leaves an
\tr\ at $(x_1,a+1)$, and every tile below it in that column is a \tv\ or a \tc, untouched by the move. With $x$
and $x_1$ known, the rectangle is rebuilt as before.

\emph{One symmetric shift.} The output is symmetric and both moves have the same stop row and type
(Theorem~\ref{thm:sync}), so undoing the second move and transposing recovers the intermediate grid and the mark,
and undoing the first move recovers the grid before the shift.

\emph{The previous mark.} Let $(x,y)$ be the mark before a shift. Walk left from it through the blanks of row $x$,
never stepping onto the diagonal, to the leftmost blank $(x,L)$. If $x<y$ and $L=x+1$, the mark arrived by a hop from
$(x+1,x)$: no move creates a blank at $(x,x+1)$, since $x_1\ne y$ for an upper move and $x_1>y+1$ for a lower one
(Lemma~\ref{lem:D}). Otherwise $(x,L)$ is the blank created by the previous shift, which we undo.

\emph{Stopping.} No mark after the first shift lies in row $x_0=2r-1$ (Lemma~\ref{lem:O13}), so the backward process
stops when the mark reaches row $x_0$, and the grid at that moment is $B$. Every choice is forced, so $B=\tilde B$.
\end{proof}

\begin{corollary}\label{cor:inj}
$\psi$ is injective on $\BPD(z)$.
\end{corollary}

\begin{proof}
A cell $(i,j)$ of $\psi(B)$ gives the pop $(i+j-1,j)$, and by Lemma~\ref{lem:O13} and Theorem~\ref{thm:O2} the pops
occur in order of increasing $r$ and, for equal $r$, strictly decreasing $a$. So $\psi(B)$ determines the sequence of
pops. Induct on $\lf(z)$. If $\lf(z)=0$ then $z=\one$ and Lemma~\ref{lem:S} leaves only one grid. Otherwise, if
$\psi(B)=\psi(\tilde B)$, the first pops agree, $\nabla^{\mathrm{fpf}}B$ and $\nabla^{\mathrm{fpf}}\tilde B$ lie in
the same $\BPD(s_azs_a)$ with the same images, so they are equal by induction, and $B=\tilde B$ by
Theorem~\ref{thm:P3}.
\end{proof}

\section{Counting, and the proof of Theorem~\ref{thm:main}}\label{sec:P4}

\begin{proposition}\label{prop:count}
$|\BPD(z)|=|\FD(z)|$.
\end{proposition}

\begin{proof}
Write $L=\lf(z)$. By \cite[Prop.~5.4]{HW2026}, $B\mapsto B\cup B^\T$ is a bijection from reduced symplectic bumpless
pipe dreams of $z$ onto $\BPD(z)$, and by \cite[Cor.~5.22, Lemma~5.6]{HW2026} the symplectic Schubert polynomial
$\mathfrak S^{\mathrm{Sp}}_z$ is a sum over the reduced symplectic bumpless pipe dreams of products of exactly $L$
factors $x_i+x_j$. Hamaker and Weigandt's $\mathfrak S^{\mathrm{Sp}}_z$ is the $\beta=0$ case of the symplectic
Grothendieck polynomial of Wyser and Yong as used by Marberg and Pawlowski \cite[Sec.~3]{HW2026}, and by
\cite[Thm.~3.12]{MP2020} at $\beta=0$ it equals the sum of $\mathfrak S_w$ over the fpf-atoms $w$ of $z$, which is
$\hat{\mathfrak S}^{\mathrm{FPF}}_z$ \cite[Def.~2.6]{HMP2022}. In \eqref{eq:hmp} every $D\in\FD(z)$ has $L$ cells by
Theorem~\ref{thm:HMP}. Setting all $x_i=1$ gives $2^L|\BPD(z)|=2^L|\FD(z)|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Theorem~\ref{thm:sync}, $\psi$ is defined on $\BPD(z)$; by Theorem~\ref{thm:P2} it maps into $\FD(z)$; by
Corollary~\ref{cor:inj} it is injective; and by Proposition~\ref{prop:count} the two finite sets have the same size.
\end{proof}

Computer checks agree with every step: Pang's conjecture holds for all $n\le10$ ($945$ involutions and $20{,}920$
bumpless pipe dreams at $n=10$); the reconstruction of Theorem~\ref{thm:P3}, run on the output and pop of each of
the $181{,}423$ steps at $n=10$, returns the grid before the step every time; and the invariant of
Proposition~\ref{prop:inv} holds at every state.

\section{The Lean formalisation}\label{sec:lean}

The formalisation (Lean~4.34.0 with Mathlib) models a grid as a function $\mathbb N\to\mathbb N\to\mathrm{Tile}$
indexed from~$1$, with the pipe labels computed by propagating entry labels through the tiles. Exit labels are the
entry labels of the transpose, so the permutation of the transpose is the inverse by definition. The step is a
transition system of slides, hops, non-final shifts and final shifts, and $\psi$ is the relation that iterates it.
Table~\ref{tab:lean} lists the files. The main statements are in \texttt{Main.lean}:
\begin{itemize}
\item \texttt{psi\_total}, \texttt{psi\_functional}: every $B\in\BPD(z)$ has exactly one image;
\item \texttt{psi\_word}: the image lies in the strict lower triangle and its column reading word is an fpf-involution
word for $z$;
\item \texttt{psi\_injective}: $\psi$ is injective.
\end{itemize}
They depend only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The definitions of
reading order, reading word and fpf-involution word are written out from \cite{HMP2022}; Theorem~\ref{thm:HMP} and
Proposition~\ref{prop:count} are not formalised.

\begin{table}[h]
\small
\begin{tabular}{@{}ll@{}}
\toprule
File & Content \\
\midrule
\texttt{Basic}, \texttt{Perm}, \texttt{Uniq} & tiles, labels, permutations; Lemma~\ref{lem:B} \\
\texttt{Crossing}, \texttt{Reduced} & Lemma~\ref{lem:count} \\
\texttt{ColMove*}, \texttt{LemmaA} & the column move, Lemma~\ref{lem:A} \\
\texttt{SymShift}, \texttt{Sync} & Lemmas~\ref{lem:C}, \ref{lem:D}, Theorem~\ref{thm:sync} \\
\texttt{Step}, \texttt{Block}, \texttt{Traj} & the step, Lemmas~\ref{lem:S}, \ref{lem:O13}, \ref{lem:blanks}, pops \\
\texttt{Runs}, \texttt{O2} & Lemma~\ref{lem:runs}, Proposition~\ref{prop:inv}, Theorem~\ref{thm:O2} \\
\texttt{P3}, \texttt{P2}, \texttt{Main} & Theorems~\ref{thm:P3}, \ref{thm:P2}, Corollary~\ref{cor:inj} \\
\bottomrule
\end{tabular}
\caption{The Lean files, in the directory \texttt{SymplecticBPD}.}\label{tab:lean}
\end{table}

\section*{Declaration on the use of AI tools}
The proofs, the computer checks and the Lean formalisation were produced with Anthropic's Claude (Opus 5.5) under the
author's direction. OpenAI's Codex checked the written proofs independently, with its own implementation; its
findings (a missing hypothesis in Lemma~\ref{lem:A}, a missing subcase in Lemma~\ref{lem:D}, and a wrong claim about
hops in an earlier proof of Theorem~\ref{thm:O2}) were verified and repaired. Codex also ran a prior-work search. The
author is responsible for the content.

\end{document}